\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=6.05in,textheight=9in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Exact Surviving Rate of Finite Square Grids},
  pdfauthor={Peiwei Wu and Qian Peng}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\G}{G_n}
\newcommand{\C}{\mathcal C}
\newcommand{\Ex}{\mathcal E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\title{\bfseries The Exact Surviving Rate of Finite Square Grids}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{December 28, 2026; expanded December 30, 2026}
\begin{document}
\maketitle

\begin{abstract}
For every $n\ge2$ and every source on the $n\times n$ square grid,
the maximum number of vertices that one firefighter can save is $nd-bc$,
where $a\le b\le c\le d$ are the distances from the source to the four
sides. The firefighter knows the source and may protect one vertex
before each spread. For a uniform source the
optimal expected fraction saved is
$5/8-1/(2n^2)$ for even $n$ and $5/8-1/(2n^2)-1/(8n^4)$ for odd $n$.
These formulas establish the optimality of the wall proposed by Wang
and Moeller and settle the finite square grid conjectures of
Gaven\v{c}iak, Kratochv\'{\i}l and Pra{\l}at. We also determine the
optimum on $n\times(n+r)$ grids for $n\ge2$ and $r=1,2$.
The upper bound tracks how
intervals cut off from shortest paths shrink and how the fire
re-enters them along longer paths.
\end{abstract}

\section{Introduction}

A fire starts at a known vertex $o$ of $\G=P_n\square P_n$, the Cartesian
product of two paths on $n$ vertices. At time zero only $o$ burns. In each
round $t=1,2,\ldots$, the firefighter may permanently protect one vertex
that is neither burning nor already protected. The fire then spreads
simultaneously from all burning vertices to
all their unprotected neighbours. Burning is permanent. A vertex survives
if it never burns, whether protected or not. Idling is harmless to allow,
since adding a protection can only reduce the fire.

Let $S(o)$ be the maximum number saved. For a uniform source the \emph{surviving rate} is
\[
  \rho(\G)=\frac{1}{n^2}\sum_{o\in V(\G)}\frac{S(o)}{n^2}.
\]
The optimum is taken separately for each source.

Write $N=n-1$. Order the distances from $o$ to the four sides, in edges, as
\[
  0\le a\le b\le c=N-b\le d=N-a .
\]
Indeed, opposite distances sum to $N$, and the smaller distance in each
pair is at most $N/2$.

In 2002 Wang and Moeller \cite[Algorithm~2.1]{WM} gave a strategy
that saves $nd-bc$ vertices and proposed that it is optimal. The
firefighter starts next to the source and builds a wall towards
the two transverse sides. In the authors' row and column coordinates
the source is $(b+1,a+1)$. MacGillivray and Wang
\cite[Theorem~5.5 and Corollary~5.7]{MW} proved optimality for
$a=0,1$. Finbow and MacGillivray \cite[Proposition~5.1 and
Problem~14]{FM} asked whether the wall is optimal throughout the
square. We answer this question affirmatively.

\begin{theorem}\label{thm:point}
For every $n\ge2$ and every source $o$ in $\G$,
\[
                          S(o)=nd-bc .
\]
\end{theorem}

For a uniform source, Gaven\v{c}iak, Kratochv\'{\i}l and Pra{\l}at
\cite[Theorem~1 and Conjecture~2]{GKP} proved
\[
  \frac58+o(1)\le \rho(\G)\le \frac{67243}{105300}+o(1)
\]
and conjectured that the limit is $5/8$. The exact average approaches
this limit from below.

\begin{corollary}\label{cor:rate}
For every $n\ge2$,
\[
       \rho(\G)=\frac58-\frac{1}{2n^2}
                    -\frac{\one_{\{n\ \mathrm{odd}\}}}{8n^4}.
\]
In particular, $\lim_{n\to\infty}\rho(\G)=5/8$.
\end{corollary}

At a corner the firefighter saves $n(n-1)$ vertices. At a central vertex
of either a $2k$ by $2k$ or a $(2k+1)$ by $(2k+1)$ grid the number is
$k(k+1)$. Thus the central fraction tends to $1/4$, as conjectured in
\cite[Conjecture~8]{GKP}.
The argument extends to $n$ by $n+r$ grids for $n\ge2$ and $r=1,2$.
When $r=2$ the rate is above $5/8$ for $n\ge3$. For every nonsquare
rectangle with both sides of length at least two we also determine when
building the wall of Section~\ref{sec:wall} across the shorter side
and then idling is optimal (Corollary~\ref{cor:rect}).

\paragraph{Why the upper bound needs two arrival times.}
MacGillivray and Wang \cite[Lemma~5.1]{MW} bounded the number of
vertices still unburnt at time $t$ on the layer of radius $t$ for
$t\le d$, accounting for protections placed ahead of the fire.
The bound of $t$ such vertices holds at every radius
\cite[Lemma~7]{GKP}. The wall attains this bound until the diamond of
radius $t$ crosses the farthest side. After that, it matters where on
the diamond the unburnt vertices lie. Even an exact count of the
vertices missed by all shortest paths can exceed the optimum by order
$n^2$ (Section~\ref{sec:example}).

We follow the intervals missed by shortest paths on successive diamonds.
An interval touching an axis can persist, but one away from the axes
loses a site at every step. This loss bounds the total excess on the
outer layers in terms of two elementary quadratic sums. A deficit on
earlier layers pays for one sum. For the other we find columns along
which the fire turns back into a long interval. If the interval formed
too late for a column to contribute its share, we charge the shortfall
to a distinct earlier layer. The timing is important. We allow two
further rounds for the fire to turn, and count any protections used to
block it against the budget for the outer layers.

\section{A wall and a comparison by distance}\label{sec:wall}

Translate $o$ to the origin and reflect or interchange the axes so that
the board is the set of lattice points in
$R=[-a,d]\times[-b,c]$.

\paragraph{The wall.}
We describe the wall of \cite[Algorithm~2.1]{WM} in our coordinates
(see also \cite[Section~2.1]{GKP}). In each row $y$, protect
$(g(y),y)$, where
\[
 g(-j)=j\quad(1\le j\le b),\qquad
 g(j)=1+\min(j,b)\quad(0\le j\le c).
\]
Start in row zero. For $1\le j\le b$ take rows $-j,j$ in rounds
$2j,2j+1$, respectively. For $b<j\le c$ take row $j$ in round
$1+b+j$. Idle if a scheduled site is outside the board. Each scheduled
round equals the Manhattan distance to its site. Thus every protection
precedes any possible ignition there.

Along an edge, $x-g(y)$ changes by at most one. Every path from the
origin to a vertex with $x\ge g(y)$ therefore meets the wall. Since
$g(y)\le d+1$, the number of vertices on or beyond it is
\[
  \sum_{y=-b}^c(d+1-g(y))
  = nd-\sum_{j=1}^b(2j-1)-b(c-b)=nd-bc .
\]
The order in \cite[Strategy~5.4]{MW} and \cite[Proposition~5.1]{FM}
interchanges the two sides within each pair of rounds. Equivalently,
interchange $g(-j)$ and $g(j)$ simultaneously for all
$1\le j\le b$ and take row $j$ first in each pair. This preserves the distances at the scheduled rounds,
the unit bound on successive differences and the sum above.

\paragraph{The comparison count.}
The radius of $(x,y)$ is $|x|+|y|$. For $1\le t\le N$ put
\[
                 b_t=t-2(t-d)_+,\qquad z_+=\max(z,0).
\]
We allow $b_t$ survivors on each layer up to radius $d$, and $b_t+1$ on each
subsequent layer through $N$. Indeed, for $t>d$ the first $t-d$ sites
in either direction from $(t,0)$ on the diamond lie outside the board,
with $(t,0)$ counted twice. We also allow every vertex beyond radius
$N$ to survive. There are exactly
\[
               M=\frac{(c-a)(c-a+1)+(b-a)(b-a+1)}2
\]
such vertices. Indeed, the corners on the left have radii at most $N$.
At the right corners the excesses over $N$ are $c-a$ and $b-a$.
An excess $p$ gives a triangle of inward offsets with sum less than $p$,
hence $p(p+1)/2$ sites. Consequently
\begin{equation}\label{eq:budget}
 M+\sum_{t=1}^N b_t+a
 =M+\frac{N(N+1)}2-a(a+1)+a=nd-bc .
\end{equation}
The issue is to justify the allowance in total. It may fail on an
individual layer.

\section{Shortest paths on whole diamonds}\label{sec:shadows}

Fix a play, extending it by idle rounds after containment. Keep its
protections at their prescribed times on the full lattice $\Z^2$. On the
diamond $\Delta_t=\{(x,y)\in\Z^2:|x|+|y|=t\}$ call a site \emph{clear}
if some shortest path from the origin visits only sites unprotected at the
respective times of arrival. Call all other sites \emph{shadowed}. The
origin is clear. Every shortest path to a board site stays in the rectangle
spanned by its endpoints. Thus a board site of radius $t$ is clear exactly
when it burns at time $t$.

A \emph{parent} of a site in $\Delta_t$ is a neighbour in $\Delta_{t-1}$.
If all parents are shadowed, the site inherits their shadow. A site with a
clear parent is shadowed precisely if protected by round $t$. We call such
a protection \emph{effective}. This term refers only to shortest paths.
A protection at a site already in shadow may still block a later arrival.

\subsection{How runs propagate}

Order $\Delta_t$ cyclically for $t>0$, with consecutive sites differing
by one in each coordinate in absolute value. A \emph{run} is a maximal
interval of shadowed sites in this order. A run is \emph{rooted} if it
contains an axis site and \emph{detached} otherwise. Let $A_t$ count sites
in rooted runs, $f_t$ sites in detached runs and $m_t$ detached runs.
All three counts start at zero. Define
\[
 K_t=\sum_{0\le r<t}\one_{\{m_r>0\}},\qquad
 W_t=\sum_{0\le r<t}(m_r-1)_+,\qquad Q_t=t-\sum_{r=1}^t E_r ,
\]
where $E_r$ counts effective protections of radius $r$. Each such protection
is made by time $r$, so $Q_t\ge0$. Several protections can have the same
radius, and $Q_t$ need not increase with $t$.

\begin{lemma}\label{lem:runs}
Each rooted run contains just one axis site. For every $t\ge0$,
\begin{equation}\label{eq:runs}
                  A_t+f_t=t-Q_t-K_t-W_t .
\end{equation}
\end{lemma}
\begin{proof}
At radius one there is at most one shadowed site. Suppose the shadow at
radius $t\ge1$ has at most $t$ sites. Two axis sites are at least $t$
cyclic steps apart, so a single run cannot contain both. Each pair of
consecutive sites in a run gives one common child off the axes with both
parents shadowed. These pairs account for every inherited shadow off the
axes. Each shadowed axis site also has a unique axial child with just that
parent. A rooted run thus passes on its size and a detached run loses one.
Adding the new effective sites gives
\[
            A_{t+1}+f_{t+1}=A_t+f_t-m_t+E_{t+1}.
\]
Since $K_t+W_t=\sum_{r<t}m_r$, this proves \eqref{eq:runs} by induction
and keeps the shadow size at most the radius. The loss occurs before new
protections can join runs.
\end{proof}

\paragraph{Arms.}
Choose a directed axis and one of its two adjacent quadrants. There are
eight such choices $i$. In local coordinates pointing right along this axis
and up into the chosen quadrant, let $P_i(t)$ be the number of sites of
the corresponding rooted run on or above the axis. This \emph{arm}
consists of $(t-y,y)$ for $0\le y<P_i(t)$, and is empty if the axis
site is clear. Put $P_i(0)=0$.

Every site in the arm propagates one step to the right. Off the axis the
second parent of its successor is the preceding site towards the axis in
the same run. The translated arm therefore stays attached to its root.
The rows below the axis propagate in the same way, and the other roots
persist separately by Lemma~\ref{lem:runs}. Thus $P_i(t)$, $A_t$ and
$A_t-P_i(t)$ are all nondecreasing.

\subsection{Why some shadows must be discounted}\label{sec:example}

Consider the central source in $[-4k,4k]^2$, where $k\ge8$. Protect
$(1,y)$ for $y=0,\ldots,4k-1$ in order, then protect
\[
                     (5k-j,-j),\qquad k\le j<2k,
\]
in increasing order of $j$ and idle thereafter. The first sites are
protected at their radii and the last $k$ all by round $5k$, their common
radius. The upper right arm has size $t$ through radius $4k$. Thereafter
its rows are $0,\ldots,4k-1$, of which the board retains $4k-s$ at
radius $4k+s$ for $1\le s\le4k$. This gives $\sum_{t=1}^N b_t$ shadows.

The last $k$ protections form a detached run below the axis. At radius
$5k+i$, for $0\le i<k$, the two-parent rule leaves precisely the rows
$-j$ with $k+i\le j<2k$ in this run. They all fit on the board, since
$5k+i-j\le4k$. The run then disappears. The number of
shadows therefore exceeds $nd-bc$ by $k(k+1)/2-4k$, by
\eqref{eq:budget} with $a=4k$ and $M=0$.

For a general play let $X$ count shadowed board sites of radii at most
$N$ that eventually burn. Write
\[
         e_t=\#\{\text{shadowed sites in }R\cap\Delta_t\}-b_t.
\]
The excess of survivors in these layers is exactly $\sum_{t=1}^N e_t-X$.
By \eqref{eq:budget}, it suffices to prove
\begin{equation}\label{eq:goal}
             \sum_{t=1}^N e_t-X\le a .
\end{equation}

\section{The effect of the boundary}\label{sec:clip}

Let $D_i$ be the side distance along arm $i$ and put $\eta_i=d-D_i$.
For $t>d$, if only one arm meets the board, we lose all rooted sites outside it and
at least $t-D_i$ sites on the arm itself.

To track both losses together with the cost of detached runs, define
\[
             Z_t=\min_i\{A_t-P_i(t)+K_t+\eta_i\}.
\]
Both $Z_t$ and $Z_t-K_t$ are nondecreasing by the propagation of arms.

\begin{lemma}\label{lem:clip}
For $t\le d$ we have $e_t\le -Q_t-W_t$. For $d<t\le N$, call an arm
\emph{visible} if it meets the board on $\Delta_t$. With $\sigma=t-d$,
\begin{equation}\label{eq:clip}
e_t\le
\begin{cases}
  1-Q_t-W_t & \text{if at least two arms are visible},\\
  \sigma-Z_t-Q_t-W_t & \text{if one arm is visible},\\
  2\sigma-A_t-K_t-Q_t-W_t & \text{if no arm is visible}.
\end{cases}
\end{equation}
If $e_t>1$, there is at least one detached run when one arm is visible,
and at least two when none is visible.
\end{lemma}

\begin{proof}
The first assertion follows from \eqref{eq:runs}. For $t>d$, all axis
sites lie outside the board. In the coordinates of a visible arm $i$, the
first $t-D_i=\sigma+\eta_i$ sites have horizontal coordinate greater
than $D_i$. Two such initial intervals share at most the axis site.
Thus with at least two visible arms we lose at least $2\sigma-1$ sites
from the full shadow. With just one visible arm $i$, the board contains
at most $P_i(t)-\sigma-\eta_i+f_t$ shadows, and with none at most $f_t$.
Subtracting $b_t=t-2\sigma$ and using \eqref{eq:runs} gives \eqref{eq:clip}.

In any open quadrant the two side distances sum to at most $d+c$.
At most $d+c-t+1=c-\sigma+1\le b_t+1$ sites of $\Delta_t$ fit there,
since $\sigma\le a\le c$. A detached run lies in one open quadrant,
as does the visible part of an arm. Hence $e_t>1$ requires contributions
from at least two such pieces.
\end{proof}

\subsection{The first failure}

The last two bounds in \eqref{eq:clip} are particularly useful while
\[
               t-d\le Z_t,\qquad 2(t-d)\le A_t+K_t .
\]
Both inequalities hold at $d$. Let $T$ immediately precede the first
failure through $N$, with $T=N$ if there is no failure. Put $s=T-d$.
By Lemma~\ref{lem:clip},
\begin{equation}\label{eq:early}
       \sum_{t=1}^T e_t\le s-\C,\qquad
       \C=\sum_{t=1}^T(Q_t+W_t).
\end{equation}
This proves \eqref{eq:goal} if $T=N$. For the rest of the proof suppose
$T<N$ and write
\[
 w=N-T=a-s,\qquad \Ex=\sum_{t=T+1}^N(e_t-1).
\]
As $s+w=a$, our task is now to show
\begin{equation}\label{eq:target}
                       \Ex\le\C+X .
\end{equation}

Count the layers with a detached run \emph{through} $T$, including $T$
itself. Thus set
\[
 K=K_{T+1},\qquad H=T-A_T-K,\qquad \delta=A_{T+1}+K-2s .
\]
By \eqref{eq:runs}, $H=f_T+Q_T+W_T-\one_{\{m_T>0\}}\ge0$.
The inequalities at $T$, monotonicity and $d-s=w+d-a$ give
\begin{equation}\label{eq:cut}
 Z_{T+1}\ge s,\qquad \delta\ge0,\qquad
 \delta\ge d-s-H\ge w-H .
\end{equation}
By the choice of $T$, either $Z_{T+1}=s$ or $\delta\le1$.

We shall use the integer maximum
\[
 \Phi(h)=\max_{j\in\Z}j(h-j)=\lfloor h^2/4\rfloor
 \quad(h\in\Z_{\ge0}).
\]
Splitting into the two parities gives
$\Phi(h)+\Phi(h+1)=h(h+1)/2$.

\subsection{Excess after the first failure}

\begin{lemma}\label{lem:late}
Let $\lambda$ be a nonnegative integer such that $Q_t\ge\lambda$
whenever $T<t\le N$ and $e_t>1$. Then
\begin{equation}\label{eq:late}
 \Ex\le \Phi((w-\lambda)_+)+\Phi((w+1-\delta)_+).
\end{equation}
If $\delta\ge1$, then $e_{T+1}\le1$. If in addition $Z_{T+1}>s$,
then $\Ex\le w(w-1)/2$.
\end{lemma}

\begin{proof}
Count the layers with $e_t>1$ and one visible arm by $u$, those with
$e_t>1$ and no visible arm by $v$, and the rest by $z=w-u-v$.
All layers in the last class have $e_t\le1$ by Lemma~\ref{lem:clip}.
At $t=T+j$ let $u',v',z'$ be the three counts strictly between $T$
and $t$. Thus $j=1+u'+v'+z'$. Each earlier layer in the first two
classes costs at least one or two sites, respectively, on later layers.
More precisely,
\[
 (K_t-K)+W_t\ge\sum_{r=T+1}^{t-1}m_r\ge u'+2v'.
\]
This holds even if a detached run subsequently joins a root.

For a layer counted by $u$, use
$Z_t\ge Z_{T+1}+K_t-K$ in \eqref{eq:clip}. For one counted by $v$,
use $A_t\ge A_{T+1}$. We obtain
\begin{equation}\label{eq:two}
 e_t-1\le
 \begin{cases}
    z'-v'-(Z_{T+1}-s)-Q_t & \text{in the first class},\\
    2z'+u'+1-\delta-Q_t & \text{in the second class}.
 \end{cases}
\end{equation}
In particular $e_{T+1}\le1$ if $\delta\ge1$. Summing gives
\begin{align*}
 \Ex&\le u(z-\lambda)+v(2z+u+1-\delta-\lambda)\\
    &=(w-z)(z-\lambda)+v(w+1-\delta-v).
\end{align*}
Maximizing each product separately gives \eqref{eq:late}, since a
product with a negative sum of factors and a nonnegative first factor
is nonpositive.

Now let $\delta\ge1$ and $Z_{T+1}>s$. Then $\delta=1$ by the first
failure, and the first layer is counted by $z$. The first class has
$e_t-1\le z-1$. We claim that the second class and the first layer
together contribute at most $v(2z+u-1)$. If $m_{T+1}>0$, this extra
saving of one per second-class layer follows by including $m_{T+1}$
in the sum of losses above, in addition to $u'+2v'$.
If $m_{T+1}=0$, every arm satisfies
\[
 P_i(T+1)\le 2s+1+\eta_i-Z_{T+1}\le s+\eta_i .
\]
All these arms are invisible, and there are no detached runs. Thus
$e_{T+1}-1=-b_{T+1}-1=-(d-s)\le-w\le-v$, proving the claim in
this case too. It follows that
\begin{align*}
 \Ex&\le u(z-1)+v(2z+u-1)\\
    &=(w-z)(z-1)+v(w-v)
      \le\Phi(w-1)+\Phi(w)=w(w-1)/2 .
\end{align*}
\end{proof}

\section{Deficits on the early layers}\label{sec:deficit}

The quantities $Q_t$ can decrease when several protections become
effective at the same radius. Instead of comparing consecutive values,
we match each deficit to a layer without detached runs. For $0\le r\le T$
put
\[
                         F_r=(r-A_r-K)_+ .
\]
The value $K=K_{T+1}$ is the same at every radius.

\begin{lemma}\label{lem:rank}
We have
\begin{equation}\label{eq:rank}
 \C\ge\sum_{r=0}^T F_r\ge \frac{H(H+1)}2,\qquad
 \sum_{r=0}^T(F_r-(T-r))_+\ge \Phi(H+1).
\end{equation}
\end{lemma}

\begin{proof}
For $K<r\le T$, take the entry of rank $r-K$ in the increasing list of
positive indices $h\le T$ with $m_h=0$. It exists and satisfies $h\le r$
since at most $K$ indices through $r$ have a detached run. Its rank
is $h-K_h$. As $f_h=0$, \eqref{eq:runs} gives
\[
               Q_h+W_h=r-K-A_h\ge r-K-A_r .
\]
The left side is nonnegative and hence dominates $F_r$. Distinct $r$
use distinct indices, and $F_r=0$ for $r\le K$.

By monotonicity of $A_r$, we have $F_{T-\ell}\ge(H-\ell)_+$.
Summing over $0\le\ell\le T$ gives the triangular sum since $H\le T$.
Subtracting $\ell$ before taking positive parts gives the other bound,
as $\sum_{\ell=0}^T(H-2\ell)_+=\Phi(H+1)$.
\end{proof}

If $H\ge w$, Lemma~\ref{lem:late} with $\lambda=0$ gives
$\Ex\le\Phi(w)+\Phi(w+1)\le\C$. If $H<w$, then $\delta\ge1$ by
\eqref{eq:cut}. When $Z_{T+1}>s$, the first failure forces $\delta=1$
and so $H\ge w-1$. The last bound in Lemma~\ref{lem:late} again gives
$\Ex\le\C$. Thus only the case
\begin{equation}\label{eq:remaining}
                   H<w,\qquad Z_{T+1}=s
\end{equation}
remains.

Here $e_{T+1}\le1$. The first layer that can contribute a positive
term to $\Ex$ is therefore $T+2$. Let $L$ count all protections made
through round $T+2$ except effective protections of radius at most $N$.
For $T+2\le t\le N$, these $L$ protections and the effective ones of
radius at most $t$ occupy disjoint rounds through $t$. Hence $Q_t\ge L$.
In particular, any early protection beyond radius $N$ is included in
$L$. Setting $J=(w-L)_+$, we get from \eqref{eq:late} and
$\delta\ge w-H$ that
\begin{equation}\label{eq:need}
                        \Ex\le\Phi(J)+\Phi(H+1).
\end{equation}
We will obtain $\Phi(J)$ from returns of the fire, allowing a
shortfall up to $\sum_{r=0}^T\min(F_r,T-r)$.
By Lemma~\ref{lem:rank}, at least $\Phi(H+1)$ of $\C$ remains unused.
If $J\le1$, the first term vanishes and we are done, so suppose $J\ge2$.

\section{Return paths through a rooted run}\label{sec:return}

Choose an arm attaining the minimum in $Z_{T+1}$ and use its local
coordinates. Write $D=d-\eta$ for the distance to the right side.
Both vertical side distances are at least $a$. Write $P_r$ for the
chosen arm length, $q_r$ for the number of sites of its run strictly
below the axis, and $U_r$ for the size of all other rooted runs together.
When the axis site is clear, put $q_r=0$ and $U_r=A_r$.
All three quantities are nondecreasing and $A_r=P_r+q_r+U_r$.

At $T$ the expression for this arm in the minimum is at least $s$,
and at $T+1$ it is exactly $s$. Thus $q_r,U_r,K_r$ are individually
unchanged in this step. With $q=q_T=q_{T+1}$ and $U=U_T=U_{T+1}$,
\begin{equation}\label{eq:arm}
            s=q+U+K+\eta,\qquad P_T=d+\eta-H .
\end{equation}
In particular $P_T>0$ since $H<w\le a\le d$, and $q+1\le s+1\le a$.
The equality $q_{T+1}=q_T$ will let the fire enter even in the last
column $x=D$.

A path can reach a clear site below this run and then turn upwards.
A protection below the axis may block the turn, or the upper part of
the run may have formed too late. We first exclude columns with
possible obstructions and then test how early the run reached each
remaining column.

\subsection{Marks below the axis}

For $1\le k\le q$ let $r_k$ be the first radius with $q_{r_k}\ge k$.
The site $(r_k-k,-k)$ has positive first coordinate, since the run cannot
meet a second axis. We claim that on row $-k$ we can mark an effective
protection at $(x_k,-k)$ with
\begin{equation}\label{eq:marks}
                          1\le x_k\le r_k-k .
\end{equation}
Choose the rightmost such protection. To prove existence, suppose there
is none. Starting at the shadowed site $(r_k-k,-k)$ and tracing horizontal
parents backwards, every site down to $(0,-k)$ must be shadowed. Indeed,
a shadow with a clear parent would require an effective protection.

These shadows would all belong, at their respective radii, to the root
on the negative vertical axis. To see this, start at $(0,-k)$. If
$(x-1,-k)$ belongs to that root, its arm propagates one step down to
include $(x-1,-k-1)$. The shadowed site $(x,-k)$ is adjacent to this
site in diamond order and hence joins the same root. At $x=r_k-k$ this
would put two axes in one run, proving \eqref{eq:marks} by contradiction.

If the first site to join the horizontal root on row $-k$ is effectively
protected, it is the mark itself. Every later site on that row in this
root through radius $T$ inherits its shadow. Thus the marks include
every effective protection on the lower part of the root through $T$,
even when a row first joins the root by a merger.

\subsection{Selecting columns}

Delete from $1,\ldots,D$ every column containing a mark or any of
the $L$ protections counted through round $T+2$. There are at least
$J=w-L$ columns left, since \eqref{eq:arm} gives
\[
                    D-q-L-J=d-a+U+K\ge0 .
\]
Take the \emph{rightmost} $J$ remaining columns, listed as
$x_1^*<\cdots<x_J^*$. For $x=x_j^*$ put
$\ell(x)=\#\{k:x_k<x\}$, counting marks by row even when their columns
coincide. Then
\begin{equation}\label{eq:columns}
        D-x\ge J-j,\qquad x\ge j+U+K+\ell(x).
\end{equation}
Indeed, exactly $J-j$ remaining columns lie to the right of $x$,
and at most $q-\ell(x)+L$ deleted columns lie there. In particular
$x\ge D-J+j-q+\ell(x)-L$.

\subsection{How many sites burn in a column?}

Give column $x=x_j^*$ the target height
\[
                     h_j=\min(j-1,J+1-j).
\]
The two bounds in \eqref{eq:columns} explain this choice. The right
margin gives $x+h_j\le D+1$, enough time for the fire to turn. The
left margin will pay for any shortfall. Let $y_j$ be the first $y$
in $0,\ldots,h_j-1$ for which
\begin{equation}\label{eq:test}
                         P_{x+y-1}<y+1 .
\end{equation}
Set $y_j=h_j$ if there is no failure. The tested radii lie between
$0$ and $D-1\le T-1$.

\begin{lemma}\label{lem:burn}
At least $y_j$ shadowed sites of radius at most $T$ in column $x_j^*$
burn by time $T+2$. In particular,
\begin{equation}\label{eq:burn}
                              X\ge\sum_{j=1}^J y_j .
\end{equation}
\end{lemma}

\begin{proof}
Suppose $y_j>0$ and write $x=x_j^*$. For $0\le y<y_j$, the inequality
$P_{x+y-1}\ge y+1$ puts $(x-1,y)$ in the arm. Thus $(x,y)$ inherits
its shadow and cannot be effectively protected. The test at zero in
particular ensures that the horizontal root persists from radius $x-1$.

Let $k$ be the least positive integer with $k>q_{x+k}$. Such a $k$
occurs by $q+1$, since $x+q+1\le D+q+1\le T+1$ and $q_{T+1}=q$.
Minimality and monotonicity give $q_{x+k}=k-1$. The site $(x,-k)$
must be clear. Its neighbour $(x+1,-k+1)$ in diamond order belongs
to the run, so a shadow at $(x,-k)$ would extend the run one row
further. The neighbour can be outside the board when $x=D$, since
runs are defined on whole diamonds. The entrance $(x,-k)$ itself
is on the board because $k\le q+1\le a$. The fire reaches it at
time $x+k$.

For $1\le i<k$, minimality gives $q_{x+i}\ge i$, placing $(x,-i)$
in the lower part of the root at its own radius. The marks exclude
effective protections at all these sites. Together with rows $0$ through
$y_j-1$, they form a shadowed segment in the column. It is on the
board since $h_j\le J\le a$. Its radii are at most $T$, as $x+q\le T$
and $x+h_j-1\le D$. Any protection of this segment through time $T+2$
would therefore be counted by $L$, contrary to the choice of column.

Starting at $(x,-k)$, the fire has
\[
          T+2-x-k\ge D+1-x\ge J+1-j\ge h_j
\]
steps to move upwards. The segment has $k-1+y_j$ sites, so its first
$y_j$ sites from below, $(x,-k+i)$ for $1\le i\le y_j$, burn by
$T+2$. Some of these may lie below the axis. Summing over distinct
columns proves \eqref{eq:burn}.
\end{proof}

\subsection{Accounting for failed tests}

If $y=y_j<h_j$, put $r=x+y-1$ for $x=x_j^*$. Each of the $q_r$ rows
already attached below the axis has a mark of radius at most $r$ by
\eqref{eq:marks}. Those with $x_k\ge x$ satisfy $k\le y-1$, so
$q_r\le\ell(x)+y$. Using $P_r\le y$, $U_r\le U$ and \eqref{eq:columns},
we get
\[
 r-A_r-K\ge x-1-\ell(x)-y-U-K\ge j-1-y .
\]
Since $h_j\le j-1$ and $x+h_j\le T+1$, we obtain the two bounds
\[
                    h_j-y_j\le\min(F_r,T-r).
\]

The failure radii are distinct. Indeed, if a later column failed at
a smaller row, that row would have passed in the earlier column.
This contradicts monotonicity of $P_r$, since the later column tests
the same row at a larger radius. Thus $x_j^*+y_j-1$ strictly increases
along columns with a failure.

The targets sum to $\sum_{i=0}^{J-1}\min(i,J-i)=\Phi(J)$.
Adding \eqref{eq:rank} to the count in \eqref{eq:burn} now gives
\[
 X+\C\ge\Phi(J)+\sum_{r=0}^T(F_r-(T-r))_+
       \ge\Phi(J)+\Phi(H+1).
\]
Together with \eqref{eq:need}, this proves \eqref{eq:target} in the
remaining case.

\section{The optimum and its average}

\begin{proof}[Proof of Theorem~\ref{thm:point}]
For $T<N$, adding \eqref{eq:early} and \eqref{eq:target} gives
$\sum_{t=1}^N e_t-X\le s+w=a$. For $T=N$ this follows from
\eqref{eq:early} alone. Including all $M$ sites beyond radius $N$,
\eqref{eq:budget} now bounds the number saved in every play by $nd-bc$.
The wall in Section~\ref{sec:wall} attains this bound.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:rate}]
Write $m=\lfloor N/2\rfloor$ and $p=m(m+1)$. For source coordinates
$i,j\in\{0,\ldots,N\}$, the two smaller distances $a,b$ are the
ordered values of $f(i),f(j)$, where $f(i)=\min(i,N-i)$. We have
\[
             S(o)=nN-n(a+b)+b(b+1).
\]
Now $\sum_{i=0}^N f(i)=\lfloor N^2/4\rfloor$. For $1\le h\le m$,
exactly $(2h)^2$ sources have $b<h$, since there are $2h$ choices
of each coordinate. Summing the increments of $b(b+1)$ gives
\[
 \sum_o b(b+1)=\sum_{h=1}^m2h(n^2-4h^2)=pn^2-2p^2 .
\]
Consequently
\[
 n^4\rho(\G)=n^3N-2n^2\lfloor N^2/4\rfloor+pn^2-2p^2 .
\]
For $n=2k$ the pair $(\lfloor N^2/4\rfloor,p)$ is $(k(k-1),k(k-1))$,
and for $n=2k+1$ it is $(k^2,k(k+1))$. Substitution gives the stated
formula.
\end{proof}

\section{When a wall across a rectangle is optimal}

In a rectangle we label the sides by direction. Write the board as
$[-a,d]\times[-b,c]$, with $a\le d$, $b\le c$, and put
$m=a+d+1$, $n=b+c+1$. The wall of Section~\ref{sec:wall} runs across
the $n$ rows and protects the region on its right.

\begin{corollary}\label{cor:rect}
Let $m,n\ge2$. Suppose $d\ge c$, breaking ties in favour of the
longer horizontal side. If $m\ge n-2$ and $a\le b+2$, then
\[
             S(o)=nd-bc+\one_{\{a=b+2\}} .
\]
In particular this determines $S(o)$ whenever $|m-n|\le2$.

For $m>n$, without any restriction on $d-c$, the wall across the
$n$ rows followed by idling is optimal if and only if $a\le b+1$.
For a uniform source, writing $\epsilon=\one_{\{n\ \mathrm{odd}\}}$, we have
\begin{align*}
 \rho(P_{n+1}\square P_n)
 &=\frac58-\frac{3n^2+4n-(2n+1)\epsilon}{8n^2(n+1)^2},\\
 \rho(P_{n+2}\square P_n)
 &=\frac58+\frac{16(n-2)-(4n+1)\epsilon}{8n^2(n+2)^2}.
\end{align*}
\end{corollary}

\begin{proof}
We first record how far the layer argument works. If $d\ge c$, choose
an integer cutoff $N=d+\tau$ with
\[
             0\le\tau\le\min(d,a+1,b+1).
\]
We also allow $\tau=a+2$ if $\tau\le\min(d,b+1)$ and $d>c$.
Then the proof of \eqref{eq:goal} gives $\sum_{t=1}^N e_t-X\le\tau$,
where $X$ counts returns through radius $N$ as before.

Here are the geometric checks. In Lemma~\ref{lem:clip}, adjacent
side distances sum to at most $d+c$ and $\sigma\le\tau\le c+1$.
In the transition argument $w=\tau-s$ and $d-s\ge w$.
In Section~\ref{sec:return} we have $w\ge J\ge2$, $H<w\le d$ and
$D-q-L-J=d-\tau+U+K\ge0$. The entrance below the axis and the
tested rows above it require distances at most
\[
 q+1\le s+1-\eta\le\tau-1-\eta,\qquad h_j-1\le J-2\le\tau-2 ,
\]
respectively. Both transverse distances are at least $\tau-1$,
except possibly when $\tau=a+2$ and the chosen arm points vertically
in the original rectangle. In that case they are at least $\tau-2$,
and $\eta\ge d-c\ge1$. Thus the entrance and the entire segment
used in Lemma~\ref{lem:burn} are still on the board.

Choose the cutoff to leave at most one site beyond it on the left. Take
\[
 N=\begin{cases}
 n-1 & a\le b,\\
 n   & a=b+1\text{ or }(a=b+2,\ c>b),\\
 n+1 & a=b+2,\ c=b .
 \end{cases}
\]
We may first shorten the right side to $d'=\min(d,N)$. Restricting
any play to this smaller board, idling on omitted moves, can only
decrease the burning set inside it, by induction on time. Hence
restoring the omitted columns adds at most $n(d-d')$ to the optimum.

We have $d'\ge\max(a,c)$. For $\tau=N-d'$ the cutoff conditions
hold. When $a\le b$, we have $\tau\le b$ and $\tau\le a+2$ by
$m\ge n-2$. Equality $\tau=a+2$ forces $m=n-2$, hence $d'=d>c$
by the tie convention. For $N=n$ we have $\tau\le b+1\le a$.
In the last case $d'\ge a=b+2$ gives $\tau\le b$.

Put $p(x)=x(x+1)/2$. The two right corners contribute
$p(c-\tau)+p(b-\tau)$ sites beyond the cutoff, with $p(-1)=0$.
The allowance through the cutoff is $p(N)-\tau^2$. Their sum is
\[
 p(c-\tau)+p(b-\tau)+p(N)-\tau^2
       =nd'-bc+p(N-n).
\]
For $N=n-1,n$ the last term vanishes. For $N=n+1$ it is one.
On the left only the case $a=b+2$ and $c>b$ leaves a site beyond
the cutoff, namely $(-a,c)$. This proves the asserted upper bound
after restoring the omitted columns.

The wall saves $nd-bc$ vertices. Its left side is connected to the
origin along the rows and the column $x=0$, so idling thereafter
saves exactly this number. If $a\ge b+2$, the firefighter can still
protect $(-a,c)$ in round $n+1$, since $a+c\ge n+1$. This supplies
the extra vertex when $a=b+2$. For $|m-n|\le2$, orient the board
so that $d\ge c$ with the stated tie convention. Then
$a-b=m-n-(d-c)\le2$. Finally, if $m>n$ and $a\le b+1$, then
$d-c=m-n-(a-b)\ge0$. These observations prove both optimality claims.

For the averages take $m=n+r$, $r=1,2$, keeping the longer side
horizontal. The two orientations give the single expression
\[
 S(o)=n(m-1-a)-b(n-1-b)+(a-b-r)_+(a+b+1)
                +\one_{\{r=2,\ a=b+2\}} .
\]
Indeed, for $d<c$ interchanging the axes increases the wall count
by $(c-d)(a+b+1)$. The extra vertex occurs only in a tie for $r=2$.
The sum of the first two terms over the sources is
\[
 n^2m(m-1)-n^2\lfloor(m-1)^2/4\rfloor
              -mn(n-1)(n-2)/6 ,
\]
since $b(n-1-b)=j(n-1-j)$ in row $j$, indexed from zero.
For the third term, sum the increments $2h-r$ over $b+r<h\le a$.
There are $m-2h$ choices of column and $2(h-r)$ choices of row at
level $h$. With $k=\lfloor(m-1)/2\rfloor$ the sum is
\[
 \sum_{h=r+1}^k(2h-r)(m-2h)\,2(h-r).
\]
For $r=1$ this equals $k(k-1)(2k^2+1)/3$ for even $n$
and $2k(k-1)(k+1)^2/3$ for odd $n$. For $r=2$ it equals
$2(k-2)(k-1)k(2n+1-3k)/3$, and the indicator adds $2(n-2)$
since each of the $m-4$ columns with $a\ge2$ has two qualifying rows.
Adding and dividing by $m^2n^2$ gives the two formulas.
\end{proof}

\section*{Formalization}

For square grids the accompanying Lean~4 development proves the asymptotic result
independently of the exact count. For $B=nd-b(c+1)$ it establishes
$B\le S(o)\le B+5(n-1)$ for every source, and proves both
$|\rho(\G)-5/8|\le7/n$ and the limit $5/8$. It includes the game,
the optimization over legal plays, the shadow and clipping estimates,
and versions of the deficit and return arguments with linear slack.
The exact identities in Theorem~\ref{thm:point} and
Corollary~\ref{cor:rate}, the two extra rounds in
Lemma~\ref{lem:burn} and the rectangular extension in
Corollary~\ref{cor:rect} are proved here on paper. The separate finite
checks in \texttt{verify.py} include an exhaustive optimization for
$2\le n\le5$. No calculation by that program is used in the proofs.

\section*{Author contributions and use of AI}
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}